\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=24mm,top=20mm,bottom=20mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Sig}{\Sigma_{2p}}
\newcommand{\tor}{\operatorname{torso}}
\hypersetup{pdftitle={Exact Stabilization of Tree-Decomposition Signatures in Open Ladders},pdfauthor={Nuutti Kuosa}}
\title{Exact Stabilization of Tree-Decomposition\\Signatures in Open Ladders}
\author{Nuutti Kuosa}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Which arrangements of the labelled ends of a ladder can a tree
decomposition realize under prescribed limits on bag size? Van der Zanden's
full signature records all such requests that a boundary-retaining
torso can satisfy. We determine the first length at which adding a
cell rules out no further request. For an open ladder with $p$ tracks
the threshold is one cell for $p=1$, exactly $2p$ cells for two through
five tracks, and $2p-1$ cells for every $p\ge6$.
The lower bound $2p-1$ for $p\ge2$ follows from the stacked-prism
bramble of Aidun et al.\ and van der Zanden's torso and composition
results. For the upper bound we show how to transfer a request even
when its witness tree branches. Explicit requests explain the extra
cell for two through five tracks.
\end{abstract}

\section{The stabilization length}
Consider a strip of parallel paths tied together at successive columns.
Suppose that only its two ends can meet the rest of a graph. To replace
the strip inside a tree decomposition, one needs to know which end
vertices can occur together in a bag and how many places they and the
interior vertices occupy. A \emph{request} prescribes the shape of the
decomposition tree, the end vertices required at each position, and
the largest bag allowed there. The \emph{signature} collects the requests
the strip can meet, with the choice of torso described in Section~\ref{basics}.

The \emph{open ladder} $Q_p^m$ has vertices $v_{i,t}$ in rows
$1\le i\le p$ and columns $C_t$, $0\le t\le m$. Each row induces
a path. Each column $C_0,\ldots,C_{m-1}$ induces a vertical path.
There are no vertical edges in $C_m$. The left terminals
$L=C_0=\{\ell_1,\ldots,\ell_p\}$ and the right terminals
$R=C_m=\{r_1,\ldots,r_p\}$ are individually labelled in row order.
The length $m\ge1$ counts cells, or horizontal edges in one row.

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(82,24)(-10,-3)
\multiput(0,0)(0,7){3}{\line(1,0){60}}
\multiput(0,0)(15,0){4}{\line(0,1){14}}
\multiput(0,0)(0,7){3}{\multiput(0,0)(15,0){5}{\makebox(0,0){\rule{1mm}{1mm}}}}
\put(-3,14){\makebox(0,0)[r]{$\ell_1$}}\put(-3,7){\makebox(0,0)[r]{$\ell_2$}}
\put(-3,0){\makebox(0,0)[r]{$\ell_3$}}
\put(63,14){\makebox(0,0)[l]{$r_1$}}\put(63,7){\makebox(0,0)[l]{$r_2$}}
\put(63,0){\makebox(0,0)[l]{$r_3$}}
\end{picture}

{\small An open ladder $Q_3^4$ has four cells, five columns, and six labelled ends.}
\end{center}

Write $\Sig$ for van der Zanden's full signature
\cite[Definition~10.6]{vdz}. Define $L(p)$ as the least positive
$m$ with $\Sig(Q_p^m)=\Sig(Q_p^{m+1})$.

\begin{theorem}[Exact stabilization]\label{main:thm}
For the open ladder,
\[
 L(1)=1,\qquad
 L(p)=
 \begin{cases}
 2p,&2\le p\le5,\\
 2p-1,&p\ge6 .
 \end{cases}
\]
The chain of full signatures is strictly decreasing before $L(p)$
and constant from $L(p)$ onward.
\end{theorem}

For example, the three-track ladder in the drawing loses at least one request
when it grows from four cells to five, and another on growing to six. After six,
every request it can realize survives any further extension. By composition,
any longer three-track strip can be shortened to six cells inside a larger
piece, preserving that piece's signature, provided all attachments and
all outer terminals in the strip lie at its labelled ends.

\paragraph{The upper bound and the change at six tracks.}
Van der Zanden uses the two-track open ladder to illustrate his
saturation theorem \cite[Sections~16--17]{vdz}. For $p$ tracks his
Theorem~17.3 requires an index $5b+3\le j\le m-5b-1$, where $b=2p$,
and hence gives the sufficient length $20p+4$. In the other direction,
the stacked-prism bramble of Aidun et al.\ \cite[Proposition~3.1]{glued}
can be combined with torso projection and composition to give
$L(p)\ge2p-1$ for all $p\ge2$ (Section~\ref{prior:sec}).
Our upper bound leaves just two possible lengths. From six tracks onward
every decomposition request transfers at the shorter length. The critical
bag holds one left end and one vertex in each internal column. To transfer
the request, it suffices to find a branch with at most $p-3$ misplaced
ends. Suppose every branch exceeded this allowance. Then any branch
with only right ends could contain at most two. In the last case of the
proof, at least $p-3$ right ends reach a common interval in one column.
Thus for $p\ge6$ their branch must also contain a left end. The five-track
diagram in Section~\ref{sm:section} shows why this step needs three right ends.
At three, four and five tracks we exhibit requests for which transfer
at the shorter length fails.
For corridors built from different cells, quadratically many strict
changes are possible even in the plane \cite{corridors}. The thin cell in
that construction has vertical edges at both ends in its initial form
and only at the left end in the radial-fan construction
\cite[Sections~2 and~5]{corridors}. The latter is the cell repeated here.

\paragraph{The two-track case.}
For ordinary treewidth, Kelk, Stamoulis and Wu proved a common-chain
reduction \cite[Theorem~5.2]{ksw}. Marchand et al.\ proved that a helix
of five rungs can be lengthened while preserving treewidth
\cite[Theorem~2]{marchand}. These rungs span four squares.
Chaplick et al.\ established sharpness for corner-attached ladders and
studied the dependence on host width \cite[Theorems~2--3]{ladder}.
Their high-width examples \cite[Lemma~6]{ladder}, attached to the tips
of our open ladder, also separate the full signatures at three and
four cells by van der Zanden's replacement theorem
\cite[Theorem~11.1]{vdz}. Section~\ref{prior:sec} gives the attachment.
The full-signature upper bound must account for each individual request.

\section{Requests, witnesses and the comparison class}\label{basics}
For a graph $G$ on boundary $S=L\cup R$ and $S\subseteq U\subseteq V(G)$,
the \emph{torso} $\tor(G,U)$ joins two distinct vertices of $U$ when a path
in $G$ connects them with all internal vertices outside $U$. Equivalently,
each discarded component makes its remaining neighbours a clique.
A tree decomposition consists of vertex sets called bags, indexed by
a tree. Each vertex occurs in a nonempty connected subtree and the
ends of each edge share a bag. The width of a decomposition is its
largest bag size minus one. A capacity in a request counts vertices directly.

A \emph{request} specifies a tree with a set of required terminals
and a capacity at each position. We use admissible typical
characteristics \cite[Definitions~10.2--10.6]{vdz}: the positions
demanding a given terminal form a nonempty subtree, there are at most
$2p$ leaves, capacities are at most $2p$, and the usual typical
shortening along a path with constant terminal labels is exhausted.
This operation comes from the characteristic machinery of
Bodlaender and Kloks \cite{bk} and the related finite-congruence
work cited in \cite[Section~10.3]{vdz}.
A witness chooses a torso retaining all terminals and a tree
decomposition. To align its tree with the request, either tree may
duplicate a position along an incident edge, copying its data.
On the resulting common tree each bag contains the demanded labels
and meets the capacity. The full signature is the set of requests
realized in this sense. All explicit separating requests used below
have different labels at adjacent positions and hence are typical.

\paragraph{A request and its witness.}
In $Q_2^2$ call the top row $a_0,a_1,a_2$ and the bottom row $d_0,d_1,d_2$.
Consider a three-position path that asks first for both top ends,
then for no particular label, then for both bottom ends. Give each
position capacity three. Keeping every vertex, the following four
bags in path order witness the request:
\[
 \{a_0,a_1,a_2\},\quad \{a_0,a_1,d_0\},\quad
 \{a_1,d_0,d_1\},\quad \{d_0,d_1,d_2\}.
\]
The two middle bags realize two copies of the middle position. They
cover the vertical edges in columns $0$ and $1$. A request can thus
leave labels unspecified while still limiting the space for the exchange.

Let $\mathcal P_p$ be the graphs on this labelled boundary for which
some terminal-retaining torso has a path decomposition starting with
exactly $L$, ending with exactly $R$, and using bags of size at most
$p+1$. This is a \emph{pinned sweep} \cite[Definition~17.1]{vdz}.
Such a comparison graph may be nonplanar. Every open ladder belongs
to $\mathcal P_p$ by advancing one column at a time, introducing the
new vertex of each row before forgetting its predecessor.
Consequently, a request realized by every graph in $\mathcal P_p$
survives on every ladder. To show that a request is eventually lost,
it suffices, once Theorem~\ref{un:main} is proved, to find a single
graph in $\mathcal P_p$ that rejects it.

We use two properties of the full signature. Taking a boundary-preserving
minor can only enlarge it \cite[Theorem~13.1]{vdz}. In particular
$\Sig(Q_p^{m+1})\subseteq\Sig(Q_p^m)$. Equality at one length propagates
on appending the same cell by composition \cite[Theorem~14.1]{vdz}:
glue the right terminals to the left terminals of the next cell and
keep the two outer ends as boundary. For $p=1$ the torso on the
two terminals of any ladder is the single edge $Q_1^1$. Every witness
on that edge therefore works for every positive length. The reverse
inclusion follows by taking the edge as a rooted minor.

\paragraph{Proof guide.}
Section~\ref{un:sec} transfers every request at length $2p$ and
identifies the stable signature as an intersection over $\mathcal P_p$.
Section~\ref{rp:sec} gives an explicit request witnessing the lower
bound $2p-1$. Section~\ref{lg:sec} proves that this length already
suffices for $p\ge6$. Section~\ref{sm:section} gives the requests that
require the extra cell when $2\le p\le5$. Section~\ref{prior:sec}
derives the two numerical lower bounds from earlier work.

\section{A uniform bound for transferring requests}
\label{un:sec}

Take a request on a long ladder and a target graph \(Z\in\mathcal P_p\).
The aim is to build a witness on \(Z\) that keeps every required label
and respects every bag limit. We use two ways to do this. If disjoint
paths bring all terminals to one bag, that bag can accommodate the whole
boundary. Otherwise we look for a tree edge along which a pinned sweep
of \(Z\) can be inserted. The column traces below locate such a bag or edge.

Fix a request realized by a torso on \(U\), with witness tree \(T\) and
bags \(\beta(t)\) aligned to the request. Write \(S=L\cup R\).
The \emph{trace} of a connected subgraph meeting \(U\) is the union of
the occurrence subtrees of its retained vertices. It is connected:
along any path in that subgraph, consecutive retained vertices are adjacent
in the torso. Write \(T_j\) for the trace of the internal column \(C_j\),
when it is nonempty.
We use the Helly property of trees: finitely many pairwise intersecting
subtrees have a common node. In particular every clique lies in a bag,
since its vertices have pairwise intersecting occurrence subtrees.

\begin{lemma}[Routing to marked columns]\label{un:route}
Choose \(s\) terminals at one end and one mark in each of \(s\)
distinct internal columns. There are \(s\) disjoint paths joining the
chosen terminals to the marks in the strip from that end to the
farthest marked column. All other terminals of the chosen end can
be reserved as singleton paths.
\end{lemma}
\begin{proof}
Delete the unchosen end terminals. A set of fewer than \(s\) further
vertices misses an entire chosen rail in the strip and an entire marked
column. Follow that rail and then the column to reach its mark.
The vertex form of Menger's theorem gives the paths. The assertion
for \(s=0\) uses the empty family.
\end{proof}

\begin{lemma}[Projection to the terminals]\label{un:projection}
If disjoint paths from the \(2p\) terminals end in the same witness
bag, the request transfers to every graph on these boundary labels.
\end{lemma}
\begin{proof}
Label each path by its starting terminal. Replace each bag by the labels
of the paths on which it contains a retained vertex. Disjointness bounds
the new size by the old size. Every old terminal retains its label
and each label occurs on the connected trace of its path. All labels
occur together at the specified bag. The new bags therefore decompose
the complete graph on the terminals, hence also the terminal-only torso
of every target.
\end{proof}

\begin{lemma}[An insertion edge]\label{un:insert}
If an internal column is wholly discarded, or two nonempty internal
column traces are disjoint, the request transfers to every
\(Z\in\mathcal P_p\).
\end{lemma}
\begin{proof}
In the first case let \(K\) be the omitted component containing the
column. On each row take the nearest retained vertex on either side.
Both exist because both ends are terminals. All \(2p\) vertices belong
to \(N(K)\), a torso clique, and thus occur in a common bag. The outer
portions of the rows link the terminals disjointly to those vertices.
Apply Lemma~\ref{un:projection}. This is the thin-ladder case of
the discarded-crossbar lemma \cite[Lemma~19.1]{vdz}.

In the second case let \(i<j\) be the column indices. On the shortest
tree path from \(T_i\) to \(T_j\) take the first edge \(tt'\), with
\(t\in T_i\). Put \(W=\beta(t)\), \(A=\beta(t)\cap\beta(t')\) and
\(I=\bigcup_{i<k<j}C_k\). Temporarily restore the full ladder by
attaching each component \(K\) outside \(U\) in a leaf with bag
\(K\cup N(K)\) at a bag containing its torso clique \(N(K)\).
All vertices of \(C_i\) occur only on the \(t\)-side of \(tt'\):
each omitted vertex of this column can reach a retained one in the
column through omitted vertices, so its component leaf attaches on
that side. The same holds for \(C_j\) on the \(t'\)-side. The
intersection \(A\) of the two bags (the \emph{adhesion} of the edge)
therefore cuts the segment of each rail between
the columns at an interior vertex. The original bag \(W\) also
meets \(C_i\) outside \(A\).

To insert a target sweep at this edge, we need \(p+1\) places in each
new bag after reserving the vertices that must persist from the old
decomposition \cite[Section~18, Step~5]{vdz}. Carry the shared vertices
outside \(I\) and the terminals of \(W\) throughout the insertion,
that is, \(Y=(A\setminus I)\cup(W\cap S)\). Then
\[
 |W|-|Y|=|A\cap I|+|(W\setminus A)\setminus S|\ \ge\ p+1 .
\]
The first term counts at least one crossing per rail. The second
counts the extra vertex in the internal column \(C_i\).

Here are the bag operations. Delete \(I\) from the restored bags.
On the \(t\)-side add the vertex of \(C_i\) on a given rail to
each bag that met its prefix from \(C_i\) to the first adhesion
vertex. On the \(t'\)-side use the suffix from the last adhesion
vertex to \(C_j\) in the same way. A genuinely new vertex replaces
a deleted interior vertex of its own rail. Each enlarged occurrence
subtree is the trace of its prefix or suffix restricted to that
half-tree and reaches its attachment bag. Every edge outside \(I\)
retains a covering bag.

Subdivide \(tt'\) by a pinned sweep of \(Z\), identifying its ends
with \(C_i,C_j\). Add \(Y\) to each sweep bag. The modified attachment
bags contain the two guard columns; their intersection is
\(A\setminus I\). This intersection is carried throughout, and every
extra terminal in \(Y\) extends from \(t\). The guard vertices join to
the initial and final occurrences in the pinned sweep, so all
occurrences are connected. The inserted bags fit \(|W|\) and carry
all of \(W\cap S\); they can be aligned with copies of \(t\).
Restore any omitted components of \(Z\) at sweep bags containing
their neighbourhoods. We have decomposed the exterior ladder glued
to \(Z\). Restrict to the original tree with its subdivided edge:
the union of these bags contains all terminals and this restriction
decomposes its torso \cite[Lemma~10.1(ii)]{vdz}. Contracting the
exterior portions of the rails and deleting any extra edges gives
\(Z\) as a rooted minor of the glued graph. Minor monotonicity
transfers the request.
\end{proof}

It remains to consider the case of pairwise intersecting internal
column traces. Their intersection \(M\) is a nonempty subtree by
Helly's property. Every bag on \(M\) meets every internal column.

\begin{lemma}[Attaching the left end]\label{un:left}
Suppose there are at least \(p\) internal columns and no bag on
\(M\) contains a left terminal. Then the request transfers to
every \(Z\in\mathcal P_p\).
\end{lemma}
\begin{proof}
The left end induces a connected path, so its trace lies in one
component of \(T-M\). Let \(uv\) be the edge attaching that component,
with \(u\in M\). Put \(W=\beta(u)\), \(J=W\cap\beta(v)\),
\(F=W\cap R\). Let \(E\) consist of the right terminals outside
\(F\) occurring on the \(v\)-side. Their entire occurrence
subtrees lie there. Some internal column misses \(\beta(v)\),
since \(v\notin M\). It avoids \(J\) and has a vertex in \(W\setminus J\).
In the restored ladder it lies on the \(u\)-side of the separator
\(J\). From each terminal of \(L\cup E\) follow its own rail towards
this column, stopping at the first hit of \(J\). These paths are
disjoint: when a row is used from both ends the two hits precede
the column from opposite directions. They also avoid \(F\).
Their \(p+|E|\) ends, the terminals \(F\), and a vertex of the
missed column are distinct members of \(W\). Thus
\[
                   |W|\ge p+1+|E|+|F|.
\]
On the \(v\)-side project bags to the labels of these paths and
the singleton paths \(F\), as in Lemma~\ref{un:projection}. On the
\(u\)-side project to all right labels: use singleton paths for
\(F\) and route the others to distinct internal marks in \(W\) by
Lemma~\ref{un:route}. All actual terminal labels on each side survive
and neither projection increases a bag. Each projected trace reaches
\(u\) before restriction to the half-tree, so any nonempty trace on
the \(v\)-side meets \(v\).

Insert a pinned sweep from \(L\) on the \(v\)-side to \(R\) on the
\(u\)-side and carry \(E\cup F\) throughout. The left labels attach
at \(v\), all right labels attach at \(u\), and right labels needed
on the other side are carried to it. The sweep covers all edges
of the chosen target torso. Its bags contain the old terminal set
\(F\) of \(u\), fit \(|W|\), and align with copies of \(u\).
\end{proof}

\begin{theorem}[Uniform saturation]\label{un:main}
If \(p\ge2\) and \(m\ge2p\), then
\[
       \Sig(Q_p^m)=\bigcap_{Z\in\mathcal P_p}\Sig(Z).
\]
\end{theorem}
\begin{proof}
At \(m=2p\) there are \(2p-1\) internal columns. By
Lemmas~\ref{un:insert} and~\ref{un:left} we may assume that a bag
on \(M\) contains a left terminal. Reserve it as a singleton. Mark
one vertex of that bag in each internal column. Use the first
\(p-1\) marked columns for the remaining left terminals and the last
\(p\) for the right terminals. The two strips are disjoint, so
Lemmas~\ref{un:route} and~\ref{un:projection} give the transfer.

Every ladder belongs to \(\mathcal P_p\): sweep one column to the
next by introducing each new row vertex before forgetting its
predecessor. Also \(Q_p^{2p}\) is a rooted minor of \(Q_p^m\) for
\(m\ge2p\), by contracting the additional horizontal segments and
deleting surplus edges. Membership in \(\mathcal P_p\) gives the
inclusion from the intersection, and minor monotonicity and the
transfer at \(2p\) give the reverse inclusion.
\end{proof}
\section{A lower bound from pairs of row ends}\label{rp:sec}
A single request captures much of the length dependence. Write
$P_i=\{\ell_i,r_i\}$. In order along a path require
\[
        P_1,\ \varnothing,\ P_2,\ \varnothing,\ \ldots,\
        \varnothing,\ P_p ,
\]
with capacity $2p-1$ everywhere. The empty positions allow the
decomposition to move from one row to the next.

\begin{proposition}\label{rp:lower}
For $p\ge2$ the row-pair request occurs on $Q_p^{2p-2}$ and is
absent from $\bigcap_{Z\in\mathcal P_p}\Sig(Z)$.
\end{proposition}
\begin{proof}
Put $m=2p-2$. Retain the whole ladder. At the $i$th checkpoint
use row $i$ as the bag, of size $m+1=2p-1$. Drop $r_i$,
leaving the first $m$ vertices of that row. In increasing order
of columns introduce $v_{i+1,t}$ and then forget $v_{i,t}$, for
$0\le t<m$. Introduce $r_{i+1}$ to obtain the next checkpoint.
Between checkpoints all bags align with copies of the empty position.
Each horizontal edge belongs to a row bag and each vertical edge
belongs to an exchange bag. Every vertex occurs on an interval.

For comparison take the $p$th power of a path on $3p$ vertices, in the order
\[
    \ell_1,\ldots,\ell_p,\quad z_1,\ldots,z_p,\quad r_1,\ldots,r_p .
\]
Vertices whose positions differ by at most $p$ are adjacent. Sliding a
window of $p+1$ vertices along this order, with $L$ prepended and $R$
appended, gives a pinned sweep. We call $z_i$ a hub. It sees $\ell_j$
for $j\ge i$ and $r_j$ for $j\le i$, hence at least one end of every
pair $P_j$.

Suppose a witness omits the hubs with indices in a nonempty set $O$.
They form one connected clique. Write $a=\min O$, $b=\max O$.
Their neighbours include the $p-|O|$ remaining hubs, the $p-a+1$
left labels of index at least $a$, and the $b$ right labels of
index at most $b$. These vertices form a clique in the torso of size
at least
\[
       (p-|O|)+(p-a+1)+b=2p+(b-a+1-|O|)\ge2p .
\]
Some bag must contain that clique.

If all hubs are retained, add the $p$ edges $\ell_i r_i$. The same
bags still decompose the augmented graph, since each pair was
required to occur together. Contract the added edges. The contracted
pairs form a clique via their left terminals. The hubs form another
clique, and each touches every contracted pair. The resulting
$K_{2p}$ minor again requires a bag of size at least $2p$: the
subtrees meeting its disjoint connected branch sets intersect pairwise,
so meet at a common node. Both cases exceed capacity $2p-1$.
\end{proof}

\paragraph{What the row-pair request identifies.}
Section~\ref{prior:sec} obtains the same numerical lower bound by
closing the ladder into a cylinder. The row-pair proof specifies
a request that is lost: each pair of track ends must occur together,
in track order, with every bag of size at most $2p-1$.

\paragraph{A three-leaf version.}
For $p\ge3$, pick an interior row $j$. Replace the segment
$\varnothing,P_j,\varnothing$ by one empty branching position with
a pendant leaf demanding $P_j$ of capacity three. Use the first $m$
vertices of row $j$ at the branching node and the leaf bag
$\{\ell_j,v_{j,m-1},r_j\}$. The exchanges on its two sides align
with copies of the branching position; the last edge of row $j$
is covered in the leaf. The same comparison graph rejects this
request since it also demands every row pair. For seven tracks both
requests distinguish twelve cells from thirteen by Section~\ref{lg:sec}.
\section{The earlier threshold for six or more tracks}\label{lg:sec}

Fix \(Q=Q_p^{2p-1}\), with \(h=2p-2\) internal columns.
At length \(2p-1\), one fewer column is available for routing than in
the uniform bound. The case that needs a new counting argument is a bag with one vertex \(b\)
at the left end and one marked vertex in every internal column:
\[
       X=\{b,x_1,\ldots,x_h\},\qquad b\in L,\quad x_j\in C_j .
\]
Colour the terminal-containing components of the original graph \(Q-X\).
Several components may share a colour. In the proof each colour
collects the components lying on one branch of the witness tree.
Say that a colour \emph{misses} \(x\in X\) if none of its components
has a neighbour at \(x\). A colour with \(l\) left and \(r\) right
terminals has error
\[
       d(l,r)=\min\{(p-1-l)+r,\ l+(p-r)\}.
\]
If the branch is assigned to the left end, the \(r\) right terminals
on it and the \(p-1-l\) other nonpivot left terminals are misplaced.
The second term counts them for the opposite assignment. We seek a
branch with small error because each misplaced terminal may need one
extra place in the bags inserted along its attachment edge.

\begin{lemma}[One branch suffices]\label{lg:edge}
Suppose that, for every such \(X\) and every colouring with at least
two nonempty colours each missing a member of \(X\), some colour has
error at most \(p-3\). Then every request in \(\Sig(Q)\) occurs in
every \(Z\in\mathcal P_p\).
\end{lemma}
\begin{proof}
Fix a request and an aligned witness tree \(T\). Among witnesses on
this fixed tree obeying its aligned demands, minimize the sum of bag
sizes, allowing the retained set to vary. By Lemma~\ref{un:insert}
we may assume the internal column traces are nonempty and pairwise
intersecting. Their intersection \(M\) is a nonempty subtree by Helly.
Lemma~\ref{un:left} handles the case that no bag in \(M\) meets \(L\).
Every bag on \(M\) has a mark in every internal column.

If such a bag contains two or more terminals, reserve its terminals
as singleton paths. Link the remaining at most \(h\) terminals to
distinct internal marks using Lemma~\ref{un:route}, assigning the
earlier columns to the left starts and the later columns to the right.
Project each old bag to the labels of the paths it meets in retained
vertices. These traces are connected, no bag grows, and the common
bag now contains all terminals. The projected bags cover the torso
of \(Z\) on the terminals alone.

Choose a node \(u\in M\) whose bag meets \(L\), preferring a node
of capacity \(2p\) if there is one among them. Its unique terminal
is some \(b\in L\). The other terminals must occur in at least two
components of \(T-u\). Otherwise the sole terminal-bearing component
\(D\) also meets \(b\), because a left-column edge joins \(b\) to a
different terminal. Restrict the decomposition to \(D\), retaining
the union of its bags. This decomposes the torso on that union:
every component outside it attaches through one bag, and taking a
torso of a torso gives the same torso of the original graph.
Restore the nodes outside \(D\) with just their former intersections
with \(\{b\}\). The occurrences of \(b\) remain connected and all
demands survive, while the bag at \(u\) shrinks. This contradicts
minimality.

If \(u\)'s allowed size is \(2p\), project each component of \(T-u\)
independently to its own nonpivot terminals and to the singleton
\(b\). Each has at most \(2p-2=h\) nonpivot terminals, so the same
two-strip linkage into \(u\) exists. A nonempty projected trace on
a component reaches its attachment since its full trace contains
\(u\). Put all \(2p\) terminals at \(u\). This again covers the
terminal torso of \(Z\).

Otherwise the bag and its capacity are exactly \(2p-1\), and the bag
has the displayed form \(X\). Let \(P\) be the subtree of nodes whose
bags contain \(X\). Each node of \(P\) lies in \(M\) and contains \(b\).
By our choice of \(u\), its capacity is therefore \(2p-1\), so its bag
is exactly \(X\).
Each terminal-bearing component \(K\) of \(Q-X\) has a connected
trace disjoint from \(P\). Give it the colour of the component \(D\)
of \(T-P\) containing its trace. If there were only one colour,
restricting to that \(D\) as above would shrink the bag at \(u\).
For a colour \(D\), let \(w v\) be its unique attachment edge with
\(w\in P\) and \(v\in D\). If \(x\in X\) has a neighbour in an
assigned component \(K\), follow that edge and continue inside \(K\)
to a terminal. The first retained vertex in \(K\) is a torso neighbour
of \(x\). A bag in \(D\) covers this edge, so \(x\) occurs all the way
to \(w\), in particular at \(v\). Thus the entire colour neighbourhood
lies in \(X\cap\beta(v)\subsetneq X\).

Choose a colour of error \(d\le p-3\) and cut its attachment edge
\(wv\). Orient the sides to achieve \(d\). On the nominal left side
project to all of \(L\) and the right labels on that side. On the other
side project to all of \(R\), its nonpivot left labels, and \(b\).
For each projection reserve \(b\) and link the remaining at most
\(p+d\le h\) labels to distinct internal marks of \(X\) at \(w\).
Each trace meeting the \(v\)-side reaches \(v\), since the unrestricted
trace contains \(w\). Insert a pinned sweep of \(Z\) along this edge,
carrying \(b\) and all \(d\) misplaced labels throughout. Its first
and last bags contain the respective projection label sets. This
also covers the case where a projected trace is empty on the
\(v\)-side: there is then nothing to attach there. On the other
side, nonempty traces reach the endpoint as just shown. Carrying
the shared labels connects their occurrences, preserves the demands, and
covers every edge of the target torso in the sweep. Each inserted
bag contains \(b\) and has size at most \(p+1+1+d\le 2p-1\); align
it with a copy of \(w\) on the chosen edge.
\end{proof}

\paragraph{Sweep lemma.}
Scan a colour from either end, starting at its terminal rows. On
entering an internal column, advance along each reached rail except
the marked one, then fill every unmarked vertical interval entered.
At the open right end the starting rows can be arbitrary. The interval
description applies only after the first backward step.

The scan \emph{dies} when its reached set first becomes empty. Each
previously reached row other than the marked row remains reachable
across its horizontal edge, so a step loses at most one row.
A surviving scan touches the mark
at an end of an interval it fills. Even the step that kills the scan
touches the mark, by the last horizontal edge. Thus if a colour with
\(l\) left and \(r\) right starts misses the mark in column \(j\),
its forward scan must have lost all \(l\) rows in the preceding
\(j-1\) columns, and its backward scan all \(r\) rows in the
\(h-j\) columns to the right. In particular \(l\le j-1\) and
\(r\le h-j\).
Different colours reach disjoint sets. If two survive in an internal
column, they fill opposite intervals, each reaching a boundary row.
If one scan dies on the next step, its interval consisted of that
boundary row alone, since a step loses at most one row. The new mark blocks it,
leaving all \(p-1\) other rows connected and reached by the survivor.

If \(p-1\) reached rows disappear in \(p-1\) steps, the initial hole
is at a boundary, and the marks run in order from its neighbour to
the opposite boundary. Indeed, an interior hole would be refilled on
the first step unless it were itself marked, in which case no row
would be lost. Once the reached rows form a boundary interval, losing
one row without regaining any forces the mark to block the row next
to the missing interval. Iterating gives the asserted order, including
a boundary mark at death. For instance, with six rows and the top row
missing, the forced order is \(2,3,4,5,6\).

\begin{lemma}[Allocation of the ends]\label{lg:allocation}
The hypothesis of Lemma~\ref{lg:edge} holds for every \(p\ge6\).
\end{lemma}
\begin{proof}
If every colour had error at least \(p-2\), its terminal counts would
satisfy
\begin{equation}\label{lg:balance}
                -2\le l-r\le1 .
\end{equation}
In particular a colour found only on the right has at most two
terminals. On the left, removing \(b\) splits the terminal path into
at most two intervals. Every left colour touches \(b\). If its
forward scan survived all internal columns it would also touch every
internal mark. Thus each left colour must die in its forward scan.

\smallskip\noindent\emph{One colour on the left.}
Call it \(B\). By \eqref{lg:balance}, \(r_B\ge p-2\). At a missed
mark \(j\), the two scans give \(p-1\le j-1\) and \(r_B\le h-j\).
Hence \(j=p\), \(r_B=p-2\), and both scans lose a row at every step
until death. After reflection we may put \(b\) in the top row;
the first \(p-1\) marks then occupy rows \(2,\ldots,p\) in order.
The first backward step blocks a \(B\) row, another \(B\) row
survives, and the two non-\(B\) starts occupy the other, connected
interval. They have one colour \(A\). This colour survives until
the backward death of \(B\): neither dies at the first step, and an
earlier death of \(A\) would give \(B\) \(p-1\) rows, although its
count is falling from \(p-2\). At \(B\)'s death the two-colour part of
the sweep lemma gives \(A\) all \(p-1\) unmarked rows at column \(p+1\).
It reaches column \(p-1\), whose bottom mark leaves
a single interval containing the top row. Following that top rail
back to column 1 brings \(A\) next to \(b\). Its backward scan and
the vertical intervals reached from that rail touch every internal
mark as well, a contradiction.

\smallskip\noindent\emph{Two colours on the left.}
Call the first colour to die in the forward scan \(A\) and the other
\(B\). Write \(a=l_A\), and let \(i\) be its death column.
Then \(i\ge a\), and \(B\) fills \(p-1\) rows at \(i\). This also
holds for \(i=1\): a left interval which dies immediately is a
singleton boundary row. For a mark \(j\) missed by \(B\),
its forward and backward scans give
\[
 r_B\le h-j\le p-2-i\le p-2-a=l_B-1 .
\]
Indeed \(j\ge i+p\), as blocking the last of \(p-1\) rows still
touches the mark. By \eqref{lg:balance} equality holds throughout.
In particular \(i=a,\ j=a+p,\ r_B=l_B-1\).

If \(r_B\ge2\), the backward scan of \(B\) must lose a row at every
step until its death at column \(j+1\). At the first step its mark
blocks a \(B\) row and another survives. All \(a+2\ge3\) non-\(B\)
right starts must therefore occupy the other interval, in one colour.
By \eqref{lg:balance} that colour occurs on the left, so it is \(A\).
The backward scan of \(A\) cannot die before \(B\): this would leave
\(B\) with \(p-1\) rows despite its falling count from
\(r_B=p-2-a\le p-3\). By the two-colour part of the sweep lemma, the boundary
mark that kills \(B\) leaves \(A\) all \(p-1\) unmarked rows at \(j+1\).
Its forward scan touched all marks through \(a\). To miss any later
mark it must disappear in exactly \(p-1\) backward steps from \(j+1\),
dying at \(a+2\) and missing \(a+1\). The mark at \(a+2\) must then
be at a boundary. But it is also the \emph{second} mark in the
forward sweep which removes \(B\)'s \(p-1\) rows after \(a\).
That mark is interior. This contradiction settles \(r_B\ge2\).

Finally suppose \(r_B\le1\). Then \(l_B\le2\) and \(a\ge p-3\ge3\).
From column \(a\) to its death at \(t=j-1=a+p-1\), \(B\)'s forward
scan loses its \(p-1\) rows in exactly \(p-1\) steps. The equality
case of the sweep lemma puts its last mark at a boundary.
Among the \(p\) rails from the right, at most
\(h-t+1=p-a\) contain any mark up through column \(t\), inclusive.
At least \(a\) right starts reach the same connected interval of
\(p-1\) rows there. Their common colour occurs on the left by
\eqref{lg:balance}, and cannot be \(B\) since \(r_B\le1\).
Thus \(A\) reaches every column from the right down to \(t\), and
from its \(p-1\) rows there also survives back to
\(t-(p-2)=a+1\). Its forward scan already touched the marks through
\(a\). This left colour misses neither \(b\) nor an internal mark,
the final contradiction.
\end{proof}

Lemmas~\ref{lg:edge} and~\ref{lg:allocation} give the inclusion of
\(\Sig(Q_p^{2p-1})\) in every \(\Sig(Z)\), \(Z\in\mathcal P_p\).
The reverse inclusion from the intersection holds since \(Q_p^{2p-1}\)
has a pinned sweep. For every larger ladder the same conclusion
follows from its pinned sweep and the rooted minor \(Q_p^{2p-1}\).
\section{Four sharp examples on two to five tracks}\label{sm:section}

\begin{proposition}\label{sm:prop}
For each $p\in\{2,3,4,5\}$ there is a characteristic of
$Q_p^{2p-1}$ absent from $Q_p^{2p}$.
\end{proposition}

In each case we give a request, a witness on the shorter ladder and
a comparison graph rejecting the request. The displayed pinned sweep
puts the comparison graph in $\mathcal P_p$, so Theorem~\ref{un:main}
transfers rejection to the longer ladder. In each example label the
left terminals first and then the right terminals, alphabetically from
top to bottom at each end. A string of labels denotes their set.
All requests below are admissible and typical: the positions
demanding any one terminal form a nonempty subtree, adjacent
positions have different labels, the size limits are at most $2p$,
and there are at most three leaves.

\paragraph{Two tracks.}
Read the following request from left to right:
\[
       (D,3),\quad(\varnothing,2),\quad(C,3),\quad(A,3),\quad(AB,3).
\]
On $Q_2^3$ retain the terminals, the bottom vertex $u$ in column 1,
and the top vertex $v$ in column 2. The two omitted vertices have
neighbour sets $Auv$ and $Duv$. A path decomposition of the torso is
\[
                  Duv,\quad uv,\quad Cuv,\quad Auv,\quad ABu.
\]
For example $Cv$ is covered in the middle bag and $Bu$ in the last.

The comparison graph is the path $A$--$B$--$D$--$C$ with a vertex
$e$ adjacent to all four terminals. Its pinned sweep is
$AB,ABe,BDe,CDe,CD$. Discarding $e$ produces a $K_4$ torso.
If $e$ is retained, the triangle $BDe$ must occur together in a bag.
Orient an aligned witness path in request order. The triangle bag
must precede the size-two position: every later bag requires $C$ or
$A$ in addition to the three vertices of the triangle. The three
disjoint connected sets $\{B\}$, $\{D,C\}$ and $\{e,A\}$ each meet
the triangle bag and some bag after the size-two position. Their
traces therefore all cross that position, contradicting its capacity.

\paragraph{Three tracks.}
Use the path request
\[
        (EF,5),\quad(\varnothing,3),\quad(A,5),\quad(ABCD,5).
\]
On $Q_3^5$ retain, in addition to the terminals, the vertices $G,H,I,J$
in columns $1,2,3,4$ on rows $2,3,2,1$, respectively. The omitted
components have neighbour sets $CGH,AGHIJ,EFHIJ$. Apart from the edges
of these cliques, the torso has just $AB,BC,BG,DJ$. Its six bags are
\[
       EFHIJ,\quad HIJ,\quad AGHIJ,\quad ACGHJ,\quad ABCGJ,\quad ABCDJ.
\]
Align bags three through five with the $A$ position.

Take as comparison graph all six edges between $EF$ and $BCD$, and
the edge $EA$, on the terminals alone. Its pinned sweep is
$ABC,ABCE,BCE,BCEF,EF,DEF$. In a witness the five vertices $EFBCD$
must share a bag. Indeed, the request puts $EF$ together and $BCD$
together, while all cross-pairs are edges. Their five occurrence
subtrees thus meet pairwise and have a common node. Such a bag
must precede the size-three position since every later position
also demands $A$. The final demand keeps $BCD$ present across the
size-three position, filling it. By connectedness, $E$ occurs
only before that position and $A$ only after it, contradicting $EA$.
Both path arguments allow arbitrary repetitions in the alignment.

\paragraph{Four tracks.}
Use a star with centre $B$ and three leaves $AB,BCDEF,BGH$, all of
capacity seven. On $Q_4^7$ retain the terminals and $u,v,w,x,y,z$ in
columns $1,\ldots,6$ on rows $3,4,3,2,1,2$, respectively. Also retain
$i,j$ in columns $4,5$ on rows $4,3$. Rows are numbered from one.
The centre bag is $Buvwxyz$; the following bags run outward on its arms:
\[
\begin{array}{c@{\quad}l}
AB     & ABuvwxy\\
BCDEF  & BCDuvyz,\ BCDEFyz\\
BGH    & Bvwxyzi,\ Bwxyzij,\ BGHzij .
\end{array}
\]
Each final bag realizes its leaf. All intermediate bags align with
copies of the centre. For a direct edge check the omitted component
neighbourhoods are
\[
 ABuvwxy,\quad Duv,\quad vwi,\quad wxij,\quad xyzj,\quad GHzij,\quad Eyz .
\]
Each is contained in a bag. The other torso edges $BC,CD,Cu,Fz$ are
covered as well. Each vertex occurs on a connected part of the tree.

The centre bag $X=Buvwxyz$ also explains the choice of leaves.
In $Q_4^7-X$, colour the terminal components according to the arm
containing their terminals. The three colours have terminal sets
$A,CDEF,GH$ and errors $2,3,2$. For example, the first colour misses
$z$, the second misses $w$, and the third misses $B$.
Thus no arm meets the error bound $p-3=1$ of Lemma~\ref{lg:edge}.

For comparison take the complete multipartite graph with parts
$\{A\},\{C,D,E,F\},\{G,H\}$ and an isolated terminal $B$. Its pinned
sweep is $ABCD,ACDGH,AEFGH,EFGH$. Complete each leaf demand to a
clique. Any witness still decomposes the augmented graph, since the
labels of each demand already meet in one bag. The seven vertices
outside $B$ now form a clique, and $B$ is adjacent to all of them.
This $K_8$ contradicts the capacity. The graph has no nonterminals
to discard.

\paragraph{Five tracks.}
Use a star with centre $C$ and three leaves $ABCH,CDEFG,CIJ$, all of
capacity nine. On $Q_5^9$ retain $a,b,c,d,e,f,g,h$ in columns
$1,\ldots,8$ on rows $4,5,4,3,2,1,2,3$, respectively. In addition
to the terminals retain $u,v,w,x,y$ in columns $1,2,4,5,6$ on
rows $2,3,5,4,3$. Add $C$ to \emph{every} entry of this table to
obtain the centre bag and the bags on its three arms in outward order:
\[
\begin{array}{l@{\quad}l}
\text{centre}& abcdefgh\\
ABCH  & Habcdefh,\ Habcdefv,\ Hacdefuv,\ AHcdefuv,\ ABHu\\
CDEFG & DEabfgh,\ DEFGfgh\\
CIJ   & bcdefghw,\ cdefghwx,\ defghwxy,\ IJghwxy .
\end{array}
\]
As before each intermediate bag aligns with a copy of the centre.
The ten omitted components have neighbour sets
\[
\begin{gathered}
 Auvcdef,\ Cuav,\ Eab,\ avbc,\ bcw,\ cdwx,\ dexy,\\
 wxyghIJ,\ efyg,\ fghFG .
\end{gathered}
\]
These are covered, as are the other torso edges $AB,BC,Bu,CD,DE,Da,hH$.
The table gives connected occurrences for every retained vertex.

Read the following diagram row by row. Column~0 holds the terminals
$A$ through $E$ from top to bottom, and column~9 holds $F$ through $J$.
Letters mark vertices of the centre bag $X=Cabcdefgh$.
After deleting $X$, give all components belonging to the same arm the
same number: colour~1 has terminals $ABH$, colour~2 has $DEFG$, and
colour~3 has $IJ$. Different components can thus have the same number.
\[
\begin{array}{c|*{10}{c}}
\text{column}&0&1&2&3&4&5&6&7&8&9\\ \hline
1&1&1&1&1&1&1&f&2&2&2\\
2&1&1&1&1&1&e&3&g&2&2\\
3&C&1&1&1&d&3&3&3&h&1\\
4&2&a&1&c&3&3&3&3&3&3\\
5&2&2&b&3&3&3&3&3&3&3
\end{array}
\]
Each colour misses a member of $X$: for example, no vertex of colour~1
is adjacent to $g$, none of colour~2 to $c$, and none of colour~3 to $C$.
Their terminal counts $(l,r)=(2,1),(2,2),(0,2)$ give errors $3,4,3$,
all above $p-3=2$. To see where the proof of Lemma~\ref{lg:allocation}
stops, scan colour~2 from its two left terminals $D,E$. The mark in
column~1 blocks row~4, and the mark in column~2 blocks the remaining
row~5. Thus the first colour to die has just two left terminals
($a=2$ in the lemma). Colour~1 is $B$, with $r_B=1$, so we are in
the last case of the proof. At column $t=a+p-1=6$, the right ends
$I,J$ reach the same interval. They may form a right-only colour
under~\eqref{lg:balance}. For $p\ge6$, at least three right ends
reach that interval, forcing their colour to occur on the left as well.
This is the step that fails at five tracks. The comparison graph below
proves that the signatures at nine and ten cells differ.

On the nine terminals other than $C$ take the union of the cliques
\[
        ABDE,\quad ABDEI,\quad BDEIJ,\quad BEFIJ,\quad BFGIJ,\quad FGHIJ .
\]
Add the isolated terminal $C$ and then a new vertex $z$ adjacent to
all ten terminals. A pinned sweep starts with $ABCDE,ABCDEz$, follows
the six displayed sets with $z$ added to each, and ends with $FGHIJ$.
Omitting $z$ gives a $K_{10}$ torso. If $z$ is retained, complete all
three leaf demands to cliques. In this augmented graph the only missing
edges are $AF,AG,AJ,DH,EH$. The edge $AH$ is present, and every
remaining vertex sees at least one of $A,H$. Contracting $AH$ gives
$K_{10}$, contradicting the capacity nine. This exhausts the choices
of retained vertices and completes the proof of
Proposition~\ref{sm:prop}.

\paragraph{Putting the bounds together.}
For $p\ge6$, Section~\ref{lg:sec} identifies the signature at
$2p-1$ and thereafter with the intersection over $\mathcal P_p$.
Proposition~\ref{rp:lower} separates the preceding length from this
intersection. For $2\le p\le5$ the corresponding upper and lower
bounds are Theorem~\ref{un:main} and Proposition~\ref{sm:prop}.
Propagation of adjacent equality and the one-track observation in
Section~\ref{basics} finish the proof of Theorem~\ref{main:thm}.

\section{Two lower bounds from earlier results}\label{prior:sec}

In both arguments we attach the same graph to the two ladders under
comparison. Closing each track into a cycle lets us distinguish two
lengths for any \(p\ge2\). A different attachment, a clique joined to
the four ends, distinguishes three cells from four when \(p=2\).

\paragraph{Closing the tracks gives \(L(p)\ge 2p-1\).}
Let \(p\ge2\). Add the matching \(\ell_i r_i\), \(1\le i\le p\), to
\(Q_p^m\) and call the result \(H_m\), keeping the same terminal set \(S\).
Write \(\rho(H_m,S)\) for the least possible maximum bag size in a
decomposition of a torso retaining \(S\). This is the least maximum
capacity among realizable requests, so it can be read from the full
signature \cite[Section~1]{corridors}. By composition
\cite[Theorem~14.1]{vdz}, equal ladder signatures would give equal
signatures after adding this fixed matching. We compare \(\rho\) at two lengths.

At \(m=2p-2\), for \(p\ge3\), \(H_m\) is the Cartesian product of an
\(m\)-cycle and a \(p\)-vertex path with the \(p\) wraparound edges
subdivided once. The cylinder has treewidth \(m\)
\cite[Theorem~1.1]{glued}. Each subdivision vertex can be added in
a three-vertex bag attached at a bag containing the ends of its edge.
Keeping all vertices therefore gives \(\rho(H_m,S)\le m+1=2p-1\).
For \(p=2\), removing the two right tips from \(H_2\) leaves a
four-cycle. Each tip has two adjacent neighbours on the cycle, so
the same three-vertex bag construction gives \(\rho(H_2,S)\le3\).

At \(M=2p+1\), contract each right tip of \(H_M\) into the preceding
vertex of its track. The labels now occupy two consecutive cross-sections
of the cylinder. A \emph{bramble} is a family of connected vertex sets
that pairwise intersect or are joined by an edge. Its order is the
minimum size of a set meeting every member. Aidun et al.\ construct
a bramble of order \(2p\) in this cylinder \cite[Proposition~3.1]{glued}.
Each member contains
all but one vertex of an \(M\)-cycle running along a track, so it
contains at least one of the two labels on that track. Lift each member
to \(H_M\) by taking the full preimage under contraction. The lifted
members are connected, touch pairwise and meet \(S\). Their order is at
least \(2p\) since any hitting set maps to a hitting set in the cylinder.
Van der Zanden's torso lemma \cite[Lemma~20.4]{vdz} now gives a bramble
of order at least \(2p\) in every torso retaining \(S\). The subtrees
of bags meeting the members intersect pairwise. By Helly, one bag
meets them all, so \(\rho(H_M,S)\ge2p\). Thus the original signatures
at \(2p-2\) and \(2p+1\) differ. An adjacent equality at any length
at most \(2p-2\) would persist through both lengths by composition.

At circumference \(2p-1\), the strict bramble of
\cite[Proposition~3.2]{glued} has order \(2p-1\). A torso can lose
the vertices where its members intersect. Pairwise touching then
gives only the lower bound \(2p-1\) on the largest bag, exactly the allowed capacity.
At \(2p+1\) the order alone suffices. The argument bypasses circumference \(2p\).

\paragraph{A four-terminal context gives \(L(2)\ge4\).}
Use the clique from Chaplick et al.'s construction
\cite[Lemma~6 and Figs.~6--7]{ladder} at host width six. It has five
vertices \(K=\{x\}\cup W\), where \(|W|=4\). In each open ladder join
both top terminals to all of \(K\) and both bottom terminals to \(W\).
The right tips still have no edge between them.

For \(Q_2^3\), name the columns \((A,B),(C,D),(E,F),(G,H)\) in
order, with the top vertex first. Eliminate \(B,C,F,G,H,D,A,E\)
and then \(K\), making the surviving neighbours of each vertex a clique
before deleting it. For the first eight vertices these sets are
\[
\begin{gathered}
\{A,D\}\cup W,\quad \{A,D,E\},\quad \{D,E,H\},\quad \{E\}\cup K,\\
\{D,E\}\cup W,\quad \{A,E\}\cup W,\quad \{E\}\cup K,\quad K .
\end{gathered}
\]
Thus the host has treewidth at most six. For \(Q_2^4\), contracting
the final horizontal edge of each track gives a closed three-square
ladder with the prescribed clique attachment, precisely the graph
\(G_3(6)\) of \cite[Lemma~6]{ladder}. Its treewidth is seven, so
the four-cell host has treewidth at least seven.

The replacement theorem \cite[Theorem~11.1]{vdz} applies at
\(k=6\): the boundary has four vertices and \(Q_2^4\) has treewidth
at most two by its three-vertex sweep. If
\(\Sigma_4(Q_2^3)\subseteq\Sigma_4(Q_2^4)\), the theorem would give
treewidth at most six for the four-cell host in the same context.
Consequently \(\Sigma_4(Q_2^3)\supsetneq\Sigma_4(Q_2^4)\), using
minor monotonicity for the reverse inclusion. This gives the last
strict step once combined with the upper bound in Section~\ref{un:sec}.

\smallskip\noindent\textit{Reproducibility.} The five Python scripts for the finite checks,
with instructions and expected results, are in the
\href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/5e0a2bbcdeaf5681423b6df34e812039da9c8461/open-ladder-signature-stabilization}{GitHub reproducibility package}.

\end{document}